\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{17354A}
\definecolor{sea}{HTML}{006B66}
\definecolor{terra}{HTML}{AB4424}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={The Price of Ignorance: Exact Thresholds for Certifying Absence},pdfauthor={Viktor Diakin},pdfsubject={Viramelis VIII, version 2.0}}
\newtheoremstyle{vir}{8pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{vir}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cost}{\mathsf c}
\newcommand{\start}[1]{\par\medskip\noindent\textbf{\color{ink}#1}\quad}
\newcommand{\meta}[1]{{\sffamily\color{sea}\footnotesize\bfseries #1}}
\begin{document}
\thispagestyle{empty}
\noindent\meta{VIRAMELIS VIII}\hfill\meta{VERSION 2.0\quad / \quad 12 DECEMBER 2026}
\par\smallskip\hrule height .55pt\relax
\vspace{6mm}
\noindent{\color{ink}\fontsize{25}{29}\selectfont\bfseries The Price of Ignorance:\par}
\noindent{\color{ink}\fontsize{19}{23}\selectfont\bfseries Exact Thresholds for Certifying Absence\par}
\vspace{3mm}
\noindent{\large Viktor Diakin}\quad {\small Viramelis Research Project}\par
\noindent{\small Revision of \href{https://hexagonmath.org/pdf/2612.01287v1}{hexagon:2612.01287v1}\enspace $\cdot$\enspace AI contributions are detailed in Section~\ref{sec:record}.}
\par\bigskip
\noindent\meta{ABSTRACT}\par\smallskip
\noindent
An object can evade detection at tests covered by a bounded number of cyclic intervals. How many negative tests certify absence when either of two rules for the length and number of intervals may apply? We prove that regimes with equal individual optima share an optimal certificate. Yet optima differing by just one can force a joint cost arbitrarily close to twice the larger optimum. For every pair on $n$ positions the additional cost is at most $\floor{(n-2)/4}$, with equality for every multiple of four. We give an exact construction attaining both extremal scales. We also determine the cost and number of optimal certificates when one length divides the cycle size and the other is congruent to $-1$ modulo the first, under explicit budget conditions. On even cycles we solve every case with the maximal feasible domino budget as one regime. A closed-walk formulation gives a polynomial-time algorithm for nonnegative test costs in the domino case. Exhaustive checks cover 12,687 pairs of regimes.
\par\medskip
\noindent{\small\textbf{Keywords}\quad Cyclic intervals, absence certificates, hitting sets, robust testing.}
\section{From twelve tests to an extremal question}
Twelve tests are arranged in a circle. An existing object can be missed on five adjacent pairs or on three intervals of length three. Knowing which rule applies, we need six tests or four, respectively. If either rule may apply, we need eight. The earlier threshold theorem explained this example. We now ask how far the joint cost can exceed the larger individual cost.

Write $\Z_n$ for the labelled positions. A regime $(h,r)$ allows any blind profile contained in a union of at most $r$ windows $I_h(x)=\{x,\ldots,x+h-1\}$ modulo $n$. Windows may overlap. Every admissible profile is possible. A test is positive exactly when at least one present object is detected there. Outside its blind profile an object is detected with certainty. Throughout, $h,r$ are positive integers. A regime is feasible if $rh<n$. Otherwise it can hide an object everywhere.

A set $T$ certifies absence after all negative answers exactly when \emph{no} allowed regime covers $T$. A cover allows a single hidden object, whereas without a cover each present object would be detected. The same argument applies to the all-negative branch of any deterministic adaptive procedure. Write $\cost_n(h,r)$ for the minimum size in one regime. For two feasible regimes with individual costs $A\le B$ we denote the joint optimum by $C$ and the \emph{price of ignorance} by $\Delta=C-B$.

\newpage
\section{The structure of one regime}\label{sec:one}
The proof below supplies the two facts needed for the extremal question. A prescribed size has a canonical, evenly spaced representative, and in a tiling problem there is a gap above the smallest inclusion-minimal size.

\begin{theorem}[Single-regime spectrum]\label{thm:single}
For $d=n-rh>0$, the possible sizes of inclusion-minimal certificates for $(h,r)$ are exactly
\begin{equation}\label{eq:spectrum}
 L=rq+1,\qquad q\in\Z_{\ge1},\qquad Lh\le qn,\qquad (q-1)n\le L(h-1).
\end{equation}
In particular
\begin{equation}\label{eq:one}
 \cost_n(h,r)=r\ceil{h/d}+1.
\end{equation}
For every size $L$ in \eqref{eq:spectrum}, the set $F_L=\{\floor{in/L}:0\le i<L\}$ is inclusion-minimal.
\end{theorem}
\begin{proof}
List the selected positions of a minimal certificate on their increasing periodic lift, $s_{i+L}=s_i+n$. Put $f(i)=\min\{j:s_j\ge s_i+h\}$. A greedy window at $s_i$ covers the selected positions through $s_{f(i)-1}$. On a line the greedy rule is optimal because a window covering the first uncovered point can be shifted to start there without losing any later point.

Delete $s_{i-1}$. A cover by $r$ windows exists and avoids the deleted point, since otherwise it covers the original set. Cutting there and applying the greedy rule gives $f^r(i)\ge i+L-1$. Reaching $i+L$ would cover the original set. Hence $f^r(i)=i+L-1$ for every $i$, where the exponent denotes iteration. Commuting $f$ with its iterate gives
\[
 f(i-1)+L=f(i+L-1)=f^r(f(i))=f(i)+L-1.
\]
Thus $f(i)=i+q$ for some $q\ge1$, and $rq=L-1$. In particular
\begin{equation}\label{eq:local}
 s_{i+q-1}-s_i\le h-1,\qquad s_{i+q}-s_i\ge h .
\end{equation}
Summation over one period yields \eqref{eq:spectrum}.

Conversely, those inequalities imply $Lh-n\le(q-1)n\le Lh-L$, hence $L\le n$. For the lift $s_i=\floor{in/L}$, each $j$-step difference is a rounding of $jn/L$ up or down. This proves \eqref{eq:local}. A window contains at most $q$ selected points, so $r$ windows miss at least one. After deleting any point the remaining $rq$ points split, starting just after it, into $r$ consecutive blocks of $q$ points. Each fits in a window.

Finally, \eqref{eq:spectrum} bounds $q$ below by $h/d$ and above by $(n+h-1)/(d+r)$. There is an admissible integer since the entire cycle is a certificate and contains a minimal one. The least such integer is therefore $\ceil{h/d}$.
\end{proof}

\begin{corollary}[Rigidity below the next size]\label{cor:rigid}
For $n=hm$ with $h,m\ge2$, a certificate for $(h,m-1)$ of size less than $2m-1$ contains a full residue class modulo $h$. Each such class is itself optimal. When $h=2$ every certificate contains a full parity class.
\end{corollary}
\begin{proof}
Take a minimal subset. The size restriction forces $q=1$, hence $m$ gaps of at least $h$ summing to $hm$. All equal $h$. Each window meets a class once. For $h=2$, if one point of each parity is missing, removing both leaves two even paths tiled by $m-1$ pairs.
\end{proof}

\newpage
\section{Equal costs and the largest possible penalties}\label{sec:extreme}
\begin{theorem}[Uniform bounds and sharp examples]\label{thm:extreme}
Any family of feasible regimes with the same individual optimum $A$ has joint optimum $A$. For two regimes with $A<B$,
\begin{equation}\label{eq:bound}
 0\le \Delta\le \floor{\frac{A(n-B)}{n}}\le \floor{\frac{n-2}{4}}.
\end{equation}
For $h\ge2$, $t\ge1$, set $m=ht$, $n=hm$ and take $(h,m-1)$ and $(m-1,h)$. Then
\begin{equation}\label{eq:family}
 A=m,\qquad B=m+1,\qquad C=2m-t,\qquad \Delta=(h-1)t-1 .
\end{equation}
Both upper bounds in \eqref{eq:bound} are tight when $h=2$. Over all pairs the supremum of $C/B$ is $2$, even with $B=A+1$.
\end{theorem}
\begin{proof}
When the costs agree, Theorem~\ref{thm:single} gives the same $F_A$ for every regime. Otherwise rotate one optimum against the other. The mean intersection over all $n$ rotations is $AB/n$, so a union of size at most $A+B-\ceil{AB/n}$ suffices. Since $A+(n-B)\le n-1$, the product is at most $(n-1)^2/4$. Dividing by $n$ and taking floors gives the last bound.

In the proposed family the uncovered length $n-h(m-1)$ equals $h$ for both regimes. Formula~\eqref{eq:one} gives $A=m$ and $B=h\ceil{(m-1)/h}+1=m+1$. The rotation bound gives $C\le 2m-t$, since $AB/n=t+1/h$.

For the converse, a set of size at least $2m-1$ already meets the desired lower bound. A smaller joint certificate must contain a complete class $P$ modulo $h$ by Corollary~\ref{cor:rigid}. Partition the cycle into $m$ columns
\[
 D_j=\{j+im:0\le i<h\},\qquad 0\le j<m .
\]
Each complement is tiled by $h$ windows of length $m-1$, so every column must be hit. Since $h\mid m$, exactly $t$ columns are contained in $P$ and all the rest avoid it. We need $m-t$ further positions, proving \eqref{eq:family}.

Taking $h=2$ gives $\Delta=n/4-1$ for every $n=4t$. Taking $t=1$ gives $C/B=(2h-1)/(h+1)=2-3/(h+1)$. A union gives $C\le A+B$, and equal costs entail no penalty. Thus the supremum is never attained.
\end{proof}

\start{Two comparisons on the same cycle.}
For $n=100$ one can maximize the number of additional tests or obtain a larger proportional loss with fewer tests. These are different parameter choices.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Regimes & $A$ & $B$ & $C$ & $\Delta$ & $\Delta/B$\\
\midrule
$(2,49)$ and $(49,2)$ & 50 & 51 & 75 & 24 & $47.1\%$\\
$(10,9)$ and $(9,10)$ & 10 & 11 & 19 & 8 & $72.7\%$\\
\bottomrule
\end{tabular}
\end{center}
In the second row, all ten multiples of ten together with $9,18,\ldots,81$ work. The eleven multiples $0,9,\ldots,90$ are spaced at least nine apart around the cycle.

\newpage
\section{Closed walks and optimal certificates}\label{sec:walk}
The next representation will let us count optimal sets, control how often they visit a given residue class, and optimize the cost of tests with unequal prices. Here the window length is $k$ and $d=n-rk>0$. A walk records successive visits on an unwrapped cycle. Its winding number is the total displacement divided by $n$.

\begin{lemma}[Walk criterion]\label{lem:walk}
A set $T$ certifies absence for $(k,r)$ precisely when, for some integer $q\ge1$ with $L=rq+1\le n$, there is an increasing sequence
\[
 y_0<y_1<\cdots<y_L=y_0+qn,\qquad y_{j+1}-y_j\ge k,
\]
whose first $L$ residues modulo $n$ lie in $T$. Repeated residues are allowed.
\end{lemma}
\begin{proof}
For a minimal subset of $T$, use the lift in \eqref{eq:local} and take $y_j=s_{jq}$. Each step advances $q$ selected indices and the total advance is $qn$. Conversely, extend the sequence periodically by $y_{j+L}=y_j+qn$. A window on the original cycle lifts to $q$ disjoint copies on the cycle of length $qn$. Each copy contains at most one visit, counting the wrap-around gap. Thus $r$ windows cover at most $rq<L$ visits, even if some visits have the same residue modulo $n$.
\end{proof}

\begin{proposition}[All minimum sets for one regime]\label{prop:word}
Put
\[
 q=\ceil{k/d},\qquad L=rq+1,\qquad \delta=qd-k .
\]
Choose a starting position and any ordered list of $L$ nonnegative integers with sum $\delta$. Walk with successive steps $k$ plus these entries. The visited residues before the return are distinct and form an optimum. The number of optimal sets on the labelled cycle is
\begin{equation}\label{eq:onecount}
 \frac{n}{L}\binom{L+\delta-1}{L-1}.
\end{equation}
\end{proposition}
\begin{proof}
The total displacement is $kL+\delta=qn$. By Lemma~\ref{lem:walk} the support is a certificate. Its size must be at least $L$ by Theorem~\ref{thm:single}, proving distinctness.

To verify the count, list the support in cyclic order on its periodic lift. Every one of the $L$ steps advances at least $q$ indices by \eqref{eq:local}, since $q-1$ consecutive index increments span at most $k-1$ positions. The sum of advances is $qL$. Thus every step advances exactly $q$ indices, and the support and starting position determine the entire walk. Conversely every optimum admits this walk starting at any of its positions. There are $n$ choices of start and $\binom{L+\delta-1}{L-1}$ weak compositions, with exactly $L$ representations per set.
\end{proof}

\start{Why the longer walks matter.}
For $n=18$, $(k,r)=(5,3)$, we have $q=2$, $L=7$ and $\delta=1$. Starting from zero and taking six steps of five and one step of six gives
\[
 0,\ 5,\ 10,\ 15,\ 2,\ 7,\ 12,\ \color{sea}{0}\pmod{18}.
\]
There are 18 optimal sets by \eqref{eq:onecount}. Three windows can hit at most six of the seven visits. A single turn would miss this construction.

\start{Explicit sets in Theorem~\ref{thm:extreme}.}
Take all multiples of $h$ and add $i(m-1)\bmod n$ for $0\le i\le m$. These $m+1$ visits come from $m$ steps of length $m-1$ and one of length $m$, making $m^2/n=t$ turns. Lemma~\ref{lem:walk} applies since $m+1=ht+1$. Exactly $t+1$ visits are multiples of $h$, so the union has size $2m-t$.

\newpage
\section{A formula for two interval lengths}\label{sec:main}
Fix $n=hm$ with $h,m\ge2$. The first regime is $(h,m-1)$. We now vary the second regime $(k,r)$, keeping $d=n-rk>0$. Write $N$ for the number of minimum joint sets, with rotations counted separately whenever the sets differ.

\begin{theorem}[A residue-class formula]\label{thm:main}
Suppose $k=ha-1$ with $a\ge2$ and $d\ge h$. Define
\begin{equation}\label{eq:param}
 \ell=\frac{r-d}{h}=ra-m,\quad q=\ceil{k/d},\quad
 \delta=qd-k,\quad p=a+\ell q .
\end{equation}
Then
\begin{equation}\label{eq:full}
\begin{array}{c|c|c}
\text{Condition} & C & N\\ \hline
 \ell<0 & m & h\\[2pt]
 \ell=0 & m+(h-1)a & h r^a\\[2pt]
 \ell>0 & m+(h-1)p & \displaystyle\frac{n}{p}\binom{p+\delta-1}{p-1}
\end{array}
\end{equation}
Every optimum contains a unique full class modulo $h$. In all three rows the price relative to the larger individual cost is $C-\max\{m,rq+1\}$.
\end{theorem}

\start{First reduction.}
If $\ell<0$, a class $P$ of size $m$ suffices since a $k$-window meets it in at most $a$ positions and $ra<m$. Corollary~\ref{cor:rigid} classifies all solutions of that size.

Suppose $\ell\ge0$. Since $m=da+\ell k$, $q\le a$ and $k=ha-1$,
\begin{equation}\label{eq:small}
 m-(h-1)p=(d-h+1)a+\ell\bigl(k-(h-1)q\bigr)\ge a\ge2.
\end{equation}
The claimed size is therefore below $2m-1$. Any set of that size or smaller certifying the first regime contains a full class $P$, and cannot contain two. Rotate to $P=0\bmod h$.

\begin{lemma}[Visits outside the class]\label{lem:excursion}
Let $S$ be any inclusion-minimal certificate for the second regime and let $|S|=ru+1$. If $\ell\ge0$, then
\[
 |S\setminus P|\ \ge\ (h-1)(a+\ell u)\ \ge\ (h-1)p .
\]
\end{lemma}
\begin{proof}
Follow the $u$-index walk on $S$ from Lemma~\ref{lem:walk}. It visits every point of $S$ once since $\gcd(u,ru+1)=1$. Its length in steps is $L'=ru+1$ and the total excess over steps of length $k$ is $D=ud-k\ge0$. Thus $u\ge q$ and $L'-D=h(a+\ell u)$.

If the walk misses $P$, all $L'$ positions lie outside it and $L'>(h-1)(L'-D)/h$. Otherwise break the cyclic walk into successive returns to $P$. For a return of $j$ steps with excess $e$, we have $jk+e\equiv0\bmod h$, so $e\equiv j\bmod h$. It contributes $j-1$ points outside $P$ and
\begin{equation}\label{eq:return}
 j-1\ \ge\ \frac{h-1}{h}(j-e).
\end{equation}
For $j<h$ this follows from $e\ge j$, and for $j\ge h$ it follows from $e\ge0$. Summing proves the claim.
\end{proof}

\newpage
\subsection{Construction and counting above the threshold}
A joint certificate of size below $2m-1$ contains $P$ and a minimal second-regime subset $S$. Lemma~\ref{lem:excursion} proves the required lower bound. Larger sets satisfy the same bound by \eqref{eq:small}.

Equality in \eqref{eq:return} permits exactly two types of return to $P$. Write $X$ for $h$ steps of length $k$, and $Y$ for one step of length $k+1$. A return of type $X$ visits each nonzero residue once. The second stays in $P$. For every $\ell\ge0$, start anywhere in $P$ and concatenate, in any order,
\[
  p\text{ copies of }X\qquad\text{and}\qquad \delta\text{ copies of }Y .
\]
This gives $hp+\delta=rq+1$ steps and excess $\delta$. Proposition~\ref{prop:word} makes the visited set $S$ optimal for the second regime. Adding $P$ gives exactly $m+(h-1)p$ positions.

Suppose now that $\ell>0$. Equality in Lemma~\ref{lem:excursion} forces $u=q$. Every joint optimum $T$ therefore equals $P\cup S$ for some walk of the displayed form. We must check that distinct walks do not create an unaccounted multiplicity when we add the full class.

Mark a vertex of $T$ in residue $-1\bmod h$. It is reached immediately after the first step of an $X$ block. Starting there, the next vertex from $x$ is determined by the rule
\[
  x\longmapsto
  \begin{cases}
  x+k,& x+k\in T,\\
  x+k+1,& x+k\notin T .
  \end{cases}
\]
Indeed, a step of length $k+1$ starts and ends in $P$. The skipped candidate $x+k$ lies outside $P$ and cannot lie in $S$, because the next vertex of $S$ at distance at least $k$ is the $q$-th successor by \eqref{eq:local}. Thus it is missing from $T$. A step of length $k$ plainly reaches $T$.

The mark fixes the start of its $X$ block by subtracting $k$. The rest of the walk is consequently unique. For a fixed class there are $m$ choices for this block's start and $\binom{p+\delta-1}{p-1}$ arrangements after it. Each set has precisely $p$ possible marks. Multiplication by $h$ gives the last row of \eqref{eq:full}.

\subsection{Counting at the threshold}
When $\ell=0$, we have $r=d$, $m=ra$ and $n=r(k+1)$. Now the minimal subset of the second regime inside a joint optimum can be larger than $rq+1$. A separate count is needed.

With $P$ fixed, partition the cycle into columns of equal residues modulo $ha=k+1$. Each column has $r$ points. Its complement consists of $r$ windows of length $k$. Thus outside $P$ an optimum picks exactly one point in each of the $(h-1)a$ columns. Write it as
\[
  bh+c+ha\,j_{b,c},\qquad
  0\le b<a,\quad 1\le c<h,\quad j_{b,c}\in\Z_r .
\]
We claim that the necessary and sufficient condition is
\begin{equation}\label{eq:chain}
 j_{b,c+1}=j_{b,c}-1\pmod r\qquad(0\le b<a,\ 1\le c<h-1).
\end{equation}

\newpage
To see this, a cover of $P$ by $r$ windows has to partition it into blocks of exactly $a$ consecutive class points. The boundaries of the blocks lie just after the points $bh+ha j$ for a fixed $b$ and all $j\in\Z_r$. At boundary $j$, let $t_j$ be the number of positions covered to the right of that block's last class point by its own window. Each $t_j$ ranges independently from $0$ to $h-2$, as a window has $h-2$ spare positions beyond the span of its $a$ class points. In the gap at boundary $j$, offset $c$ is covered precisely when
\begin{equation}\label{eq:offset}
 t_j\ge c \quad\text{or}\quad t_{j+1}\le c-2.
\end{equation}
All other gaps are internal to the blocks and covered.

Suppress $b$ in the subscripts. If \eqref{eq:chain} holds, covering offset $1$ requires $t_{j_1}\ge1$. Inductively, $t_{j_c}\ge c$ forces $t_{j_{c+1}}\ge c+1$ by \eqref{eq:offset}. This ends at $h-1$, which is impossible. Conversely, if the chain fails at $c$, take $t_{j_c}=c$ and all other $t_j=c-1$. The left window covers all chosen offsets up to $c$. The right window covers offset $c+1$ because $j_{c+1}+1\ne j_c$, and covers every higher offset as well. This gives a cover. The argument includes $h=2$, when the chain is empty and $t_j=0$.

For each $b$ the initial row $j_{b,1}$ now determines the other choices. This gives $r^a$ sets per class and completes the proof of Theorem~\ref{thm:main}. \hfill$\square$

\section{Dominoes and the original threshold}\label{sec:domino}
\begin{corollary}[Every feasible second regime]\label{cor:parity}
Let $n=2m\ge4$. For $(2,m-1)$ and any feasible $(k,r)$, the following rules give $(C,N)$.
\begin{itemize}
\setlength\itemsep{1pt}
\item If $d=n-rk=1$, then $(C,N)=(n,1)$.
\item If $k$ is even, then $(C,N)=(m,2)$.
\item For odd $k\ge3$ and $d\ge2$, use \eqref{eq:param}--\eqref{eq:full} with $h=2$.
\item For $k=1$ and $d\ge2$, put $z=\max(0,r+1-m)$. Then $C=m+z$ and $N=2\binom{m}{z}$.
\end{itemize}
\end{corollary}
\begin{proof}
When $d=1$, the complement of any position can be tiled by $r$ windows. For even $k$, any $r$ windows hit at most $rk/2<m$ points of a parity class. The third case follows from Theorem~\ref{thm:main}. For $k=1$ only size matters in the second regime, and the full parity class is unique since $m+z<n$.
\end{proof}
\start{The earlier threshold as a special case.}
Take odd $k\ge3$, $n=2kt$, $r=2t-1$ and $a=(k+1)/2$. Here $d=k$, $q=1$, $\delta=0$, $\ell=t-a$. Hence
\begin{equation}\label{eq:old}
 (C,N)=
 \begin{cases}
 (kt,2),& t<a,\\
 ((k+1)t,2k^a),&t=a,\\
 ((k+1)t,2k),&t>a .
 \end{cases}
\end{equation}
The surcharge is zero below the threshold and $t$ thereafter. The number of optimal sets jumps at the threshold and then drops to $2k$.

\newpage
\start{Six, four, eight, and eighteen.}
For $k=3,t=2$ the two regimes are $(2,5)$ and $(3,3)$. Fixing the even class forces a choice from each of $\{1,5,9\}$ and $\{3,7,11\}$. Every choice works by the threshold count, so there are $2\cdot3^2=18$ optimal sets. One of them is shown below. The two triangles extend the even class and complete the four multiples of three.

\begin{center}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}*{12}{c}@{}}
\toprule
$0$&$1$&$2$&$3$&$4$&$5$&$6$&$7$&$8$&$9$&$10$&$11$\\
\midrule
\color{sea}$\bullet$&$\circ$&\color{sea}$\bullet$&\color{terra}$\blacktriangle$&
\color{sea}$\bullet$&$\circ$&\color{sea}$\bullet$&$\circ$&
\color{sea}$\bullet$&\color{terra}$\blacktriangle$&\color{sea}$\bullet$&$\circ$\\
\bottomrule
\end{tabular}
\end{center}

\start{A direct check of the old lower bound.}
For $t\ge a$ fix the even class and put
\[
 H_j=\{1+2kj+(k+1)i\bmod n:0\le i<k\},\qquad 0\le j<t .
\]
Since $\gcd(k+1,2k)=2$, these sets partition the odd positions. The gaps in $H_0$ are $k+1$ and $n-(k-1)(k+1)$, positive and congruent to $1\bmod k$. Every complement is tiled by $2t-1$ windows of length $k$, so each group must be hit. Adding the odd multiples of $k$ suffices. For $t<a$, the even class alone works since $(2t-1)a<kt$.

\section{When different tests have different costs}\label{sec:weighted}
\begin{theorem}[Weighted optimization]\label{thm:weighted}
For nonnegative costs $w_i$, a minimum-cost certificate for one feasible regime $(k,r)$ can be found using $O(n^4)$ arithmetic operations. The same holds for $(2,n/2-1)$ paired with any feasible $(k,r)$ on an even cycle of size at least four.
\end{theorem}
\begin{proof}
For each start $s\in\Z_n$, let $D_j(x)$ be the minimum cost of a walk of $j$ steps with total displacement $x$, charging every departure, including repeats. Start with $D_0(0)=0$ and use $+\infty$ for impossible states. For steps of length at least $k$,
\begin{equation}\label{eq:dp}
 D_j(x)=\min_{0\le y\le x-k}\left(D_{j-1}(y)+w_{(s+y)\bmod n}\right).
\end{equation}
Minimize $D_{rq+1}(qn)$ over starts and $1\le q\le\floor{(n-1)/r}$. Every such walk supports a certificate by Lemma~\ref{lem:walk}, and dropping repeated charges cannot increase the cost. Conversely a cheapest certificate has a minimal subset of the same cost by nonnegativity. Its walk visits each point once and attains that cost. Store minimizing predecessors to recover a solution.

Each row uses prefix minima in $O(n^2)$ time since $x\le n\floor{(n-1)/r}$. There are at most $n$ rows per start and $n$ starts. For the joint problem, try each parity class, pay for it once and set its remaining costs to zero. Add the cheapest completion. Corollary~\ref{cor:rigid} ensures that the cheaper result is globally optimal.
\end{proof}

\start{A cheaper set can be larger.}
For $(2,8)$ and $(3,5)$ on $18$ positions, give cost one to the even positions and to $1,3,7,9$, and cost twenty to the rest. The thirteen cheap tests work. For the second regime use the walk
\[
 10,\ 14,\ 18,\ 21,\ 24,\ 27,\ 30,\ 34,\ 37,\ 40,\ 43,\ 46 .
\]
It winds twice and has eleven steps. The six cardinality optima in \eqref{eq:old} consist of a parity class and three opposite-parity positions spaced six apart, by the construction with $\delta=0$. Each uses at least one expensive position. Thus the cheapest solution costs thirteen, whereas the smallest sets cost at least thirty-one.

\newpage
\section{Verification, related work and scope}\label{sec:checks}
\start{Exact finite checks.}
The proofs are analytic. The supplementary archive includes source code, raw outputs and reproduction instructions. The main audit computes the minimum number of length-$h$ windows covering each subset $S$. Fix any $z\in S$. With $b_h(\varnothing)=0$ the recurrence is
\[
 b_h(S)=1+\min_{I_h(x)\ni z} b_h(S\setminus I_h(x)).
\]
Some window must cover $z$ and the remaining windows must cover the remainder. For each pair of lengths we group masks by the two resulting covering numbers and retain the least cardinality and its multiplicity in every group. This determines joint optima without invoking a structural lemma.

\begin{center}\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.46\linewidth}rp{.37\linewidth}@{}}
\toprule
Domain & Cases & Quantities checked\\
\midrule
All feasible regimes, $3\le n\le21$ & 599 & Cost, canonical set, count\\
All unordered pairs of distinct regimes on the same cycle, $3\le n\le21$ & 12,687 & Bound \eqref{eq:bound}, including 1,099 equal-cost pairs checked for $\Delta=0$\\
Theorem~\ref{thm:main} or Corollary~\ref{cor:parity}, $3\le n\le21$ & 310 & Joint cost and exact count\\
Fixed class, selected $18\le n\le46$ & 8 & Conditional cost and count\\
Weighted single, $4\le n\le12$ & 1,216 & Cost against blind unions\\
Weighted joint, even $4\le n\le12$ & 664 & Cost against blind unions\\
\bottomrule
\end{tabular}
\end{center}
The 310 instances combine 99 cases of Theorem~\ref{thm:main} and 277 of Corollary~\ref{cor:parity}, with overlap. The rows refer to overlapping domains. The fixed-class search tests all subsets of the remaining positions, using greedy covering at every cyclic start to decide candidacy when the size can improve or tie the best found. It assumes the class is included. The weighted audit constructs blind unions and their downward closures directly for eight cost vectors per instance, allowing zero costs. Earlier checks of the inclusion-minimal spectrum on 227 triples and 37,740 minimal sets are retained.

A separate construction test checks both coverage constraints for 5,536 examples of Theorem~\ref{thm:main} and 310 examples of \eqref{eq:family}. These checks establish feasibility of the generated sets only. The lower bounds come from the proofs.

\start{Related work.}
Reiter's closed-world assumption \cite{reiter} motivates the question of what licenses a negative conclusion. The present model requires exclusion of every permitted blind profile. Fisher's Lemma~3.6 \cite{fisher} gives the minimal nonfaces for the domino problem, including parity rigidity. The two inequalities in \eqref{eq:spectrum} coincide, in the antiweb parameter range, with Trotter's induced-subgraph conditions \cite{trotter,bruhn} under $(n,k,n',k')=(n,h-1,L,q-1)$. The spectrum is used here as a structural tool.

Circular-arc nerves \cite{nerve} give a related underlying complex. Cohen and Gonen \cite{cohen} optimize the choice of covering intervals. Circuits for circulant minors \cite{bianchi} and periodic walks on two-generator circulant digraphs \cite{echols} provide precedents for counting by step types and winding. Here the object counted is a labelled set after a whole class is added. The reconstruction in Section~\ref{sec:main} and the separate threshold count address the resulting multiplicity. We make no priority claim for the walk technique or the rotation average.

\newpage
\linespread{1.025}\selectfont
\start{Limits of the result.}
The sharp universal bound holds for every pair, with equality examples for all multiples of four. It need not give the fixed-$n$ maximum at other sizes. For example, at $n=10$ exhaustive search gives maximum zero and the bound gives two. The formulas for joint cost and multiplicity require the hypotheses of Theorem~\ref{thm:main} or Corollary~\ref{cor:parity}. Determining the maximum at each remaining cycle size and the joint optimum for arbitrary distinct lengths and budgets are open questions in this analysis.

The model does not require a list of candidate objects. It does require a justified restriction on possible blind profiles. Adding a possible object missed by every test preserves the observations while destroying the implication of absence. The mathematical guarantee therefore concerns only the declared class of objects.

\section{Research record and AI disclosure}\label{sec:record}
Viktor Diakin initiated and directed this project following a lecture by Panov on falsifiability and mathematical objectivity. He posed the motivating questions and commissioned this revision. The original model, spectrum and threshold in \eqref{eq:old} appeared in version 1.0, dated 11 December 2026. Version 2.0 adds the extremal results, counts, congruence family, weighted algorithm and expanded checks. The cost in \eqref{eq:old} is retained from version 1.0. Its count is added here.

\start{OpenAI GPT-6.2 Astra (Extra High).}
Developed the original model, threshold, spectrum, proofs, JavaScript checks and initial literature search.
\start{OpenAI GPT-6.2 (High, Mira).}
Framed questions, reviewed the original reasoning, wrote the separate C++ audit and prepared the first English manuscript and archive.
\start{Nova (ChatGPT personal agent).}
Commented on the first result and suggested opening with the twelve-test example. The underlying model and reasoning setting were unspecified.
\start{OpenAI GPT-6.3 Astra (Extra High).}
Developed the version 2.0 results and proofs, wrote the additional C++ and Python checks, revisited related work and prepared this revision. Model names and reasoning settings follow the research director's designations.


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{reiter} R. Reiter. \href{https://www.cs.ubc.ca/tr/1977/tr-77-16}{On Closed World Data Bases}. University of British Columbia, TR-77-16, 1977.
\bibitem{fisher} T. Fisher. \href{https://www.dpmms.cam.ac.uk/~taf1000/papers/hsecenc.pdf}{The Higher Secant Varieties of an Elliptic Normal Curve}. Manuscript, 30 May 2006, Lemma 3.6.
\bibitem{trotter} L. E. Trotter Jr. \href{https://doi.org/10.1016/0012-365X(75)90077-1}{A class of facet producing graphs for vertex packing polyhedra}. \emph{Discrete Mathematics} 12 (1975), 373--388.
\bibitem{bruhn} H. Bruhn and E. Fuchs. \href{https://www.uni-ulm.de/fileadmin/website_uni_ulm/mawi.inst.081/Elke/tppfive.pdf}{$t$-perfection in $P_5$-free graphs}. Preprint, 2017, Theorem 4.
\bibitem{nerve} M. Adamaszek, H. Adams, F. Frick, C. Peterson and C. Previte-Johnson. \href{https://arxiv.org/abs/1410.4336}{Nerve complexes of circular arcs}. arXiv:1410.4336, 2014.
\bibitem{cohen} R. Cohen and M. Gonen. \href{https://doi.org/10.1007/s10479-018-3025-6}{On interval and circular-arc covering problems}. \emph{Annals of Operations Research} 275 (2019), 281--295.
\bibitem{bianchi} S. Bianchi, G. Nasini, P. Tolomei and L. M. Torres. \href{https://arxiv.org/abs/1902.03115}{Circuits and circulant minors}. arXiv:1902.03115, 2019.
\bibitem{echols} I. Echols, J. Harrison and T. Hudgins. \href{https://arxiv.org/abs/2410.23417}{Periodic orbits on 2-regular circulant digraphs}. arXiv:2410.23417v4, 2025.
\end{thebibliography}
\endgroup
\end{document}